\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Choiceless polynomial time defines exactly the bounded-width constraint satisfaction problems},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\CPT}{\mathrm{CPT}}
\newcommand{\CSP}{\mathrm{CSP}}
\newcommand{\Lin}{\mathrm{Lin}}
\newcommand{\rhs}{\mathsf{rhs}}
\newcommand{\cf}{\mathsf{coef}}
\newcommand{\HF}{\mathrm{HF}}
\newcommand{\eps}{\varepsilon}
\title{Choiceless polynomial time defines exactly the bounded-width constraint satisfaction problems}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Choiceless polynomial time with counting (CPT) computes in polynomial time with hereditarily finite sets over an unordered input. A December 2026 note of Anthropic, not refereed but formalized in Lean, proves that CPT cannot decide whether a system of linear equations modulo a prime $p$ (in Lean, any integer $p\ge2$) is solvable, through explicit pairs of systems with at most six unknowns per equation. We transfer this lower bound to constraint satisfaction problems: if a finite relational structure $\Gamma$ pp-constructs the template of linear equations modulo some integer $p\ge2$, then the constraint satisfaction problem of $\Gamma$ is not CPT-definable, already on fixed reductions of these pairs. With the bounded-width theorem of Barto and Kozik this gives a dichotomy: a finite relational structure has a CPT-definable constraint satisfaction problem if and only if it has bounded width. Our part is a short composition of standard reductions; the lower bound is Anthropic's.
\end{abstract}

\section{Introduction}

For a finite relational structure $\Gamma$ with finitely many relations (a \emph{template}), $\CSP(\Gamma)$ is the class of finite structures $I$ in the signature of $\Gamma$ (the \emph{instances}) that have a homomorphism $I\to\Gamma$. The template has \emph{bounded width} if for some $k\le l$ the $(k,l)$-minimality algorithm, a local consistency check, rejects every instance outside $\CSP(\Gamma)$~\cite[Def.~65]{BKW17}; equivalently, the complement of $\CSP(\Gamma)$ is definable by a Datalog program~\cite[Sect.~5.5]{BKW17}, \cite{FV98}: propagating constraints on boundedly many variables at a time finds a contradiction in exactly the instances without a solution. Barto and Kozik~\cite{BK14}, and independently Bulatov, proved that $\Gamma$ has bounded width if and only if it does not pp-construct, for any prime $p$, the template of systems of linear equations over the field with $p$ elements~\cite[Thm.~67]{BKW17}; roughly, $\Gamma$ pp-constructs $\Gamma'$ if $\Gamma'$ is obtained, up to homomorphic equivalence, by defining relations on a power of the domain of $\Gamma$ with existentially quantified conjunctions of atoms (Section~\ref{sec:prelim}). So linear equations, which Gaussian elimination solves in polynomial time, are the obstacle for the $(k,l)$-minimality checks of every size. We use linear equations in the following form, defined for every integer $p\ge2$:
\[
\Lin_p=(\Z_p;\ S,\ O),\qquad S=\{(x,y,z):x+y=z\},\qquad O=\{1\},
\]
where $\Z_p$ is the ring of integers modulo $p$; for prime $p$, the template of systems of linear equations pp-constructs $\Lin_p$ (Section~\ref{sec:prelim}), which is the direction used below.

Choiceless polynomial time was introduced by Blass, Gurevich and Shelah~\cite{BGS99} as a model of polynomial-time computation on unordered structures that may build sets of sets of input elements but may not choose an element from a set; with a cardinality operation it is strictly more expressive than fixed-point logic with counting~\cite[Sect.~1]{DRR08}, \cite{BGS02}. We write $\CPT$ for this logic with counting. Descriptive complexity asks for a logic that defines exactly the polynomial-time properties of finite structures, and $\CPT$ was a leading candidate until~\cite{A167}. For the weaker counting logics the definable constraint satisfaction problems are known: Atserias, Bulatov and Dawar~\cite[Thm.~4]{ABD07} proved that the constraint satisfaction problem of systems of equations over a nontrivial finite abelian group is not definable in the infinitary counting logic $C^\omega_{\infty\omega}$, and observed~\cite[after Cor.~16]{ABD07} that the conjecture of Larose and Zádori~\cite{LZ07}, which the theorem of Barto and Kozik later confirmed~\cite[Sect.~5.5]{BKW17}, would make every $\CSP(\Gamma)$ either definable in Datalog (through its complement) or not definable in $C^\omega_{\infty\omega}$.

In December 2026 Anthropic released a note~\cite{A167}, not refereed, whose main theorems are formalized in Lean~4. It proves that for every prime $p$ the class of solvable systems of linear equations over $\F_p$ is not definable in $\CPT$~\cite[Thm.~1.1]{A167}, so that $\CPT$ does not capture polynomial time, and it gives explicit pairs $(U_m,T_m)$ of systems of size at most $Cm^3$ with at most six unknowns in each equation on which every choiceless program that accepts exactly one system of the pair needs more than $2^{\eps m}$ active objects, for some $\eps>0$ depending on the program~\cite[Thm.~1.2]{A167}; the Lean statements cover every integer $p\ge2$, over $\Z_p$. OpenAI~\cite{O1} stated earlier, in a preprint, that a solvability query for linear equations over $\F_3$ is not $\CPT$-definable~\cite[Thm.~1]{O1}, and Sheshadri, also in a preprint, stated that $\CPT$ with counting does not capture polynomial time even when it is extended by witnessed symmetric choice in the sense of Lichter and Schweitzer~\cite{LS24} (with witnesses checked on the whole input) and a rank operator over finite fields~\cite[Thm.~A]{She26}, with the separation checked in Lean~4 for an explicit bounded evaluator~\cite[Sect.~1.3]{She26}. The theorems of~\cite{A167} concern systems of equations given as structures whose elements are unknowns and equations. This note asks what they give for constraint satisfaction problems over a fixed template.

\begin{theorem}\label{thm:main}
For every finite relational structure $\Gamma$ with finitely many relations the following are equivalent:
\begin{enumerate}[(1)]
\item $\CSP(\Gamma)$ is definable by a sentence of $\CPT$;
\item $\Gamma$ has bounded width.
\end{enumerate}
\end{theorem}

The implication from (2) to (1) is classical: Datalog is expressible in $\CPT$. The other implication follows from the theorem of Barto and Kozik and the following transfer of~\cite[Thm.~1.2]{A167}, which is the point of this note. Let $(U_m,T_m)_{m\ge1}$ be the pairs of systems of~\cite[Thm.~1.2]{A167}, recalled in Theorem~\ref{thm:A167}, and let $\Lambda_p$, $I_p$ and $J_\Gamma$ be the template and the two reductions of Section~\ref{sec:red} ($I_p$ turns a linear system into an instance of $\Lambda_p$, and $J_\Gamma$ turns that into an instance of $\Gamma$).

\begin{theorem}\label{thm:lift}
Let $p\ge2$ be an integer and let $\Gamma$ be a finite relational structure with finitely many relations that pp-constructs $\Lin_p$.
\begin{enumerate}[(a)]
\item $\CSP(\Gamma)$ is not definable by a sentence of $\CPT$.
\item More strongly, no sentence of $\CPT$ agrees with $\CSP(\Gamma)$ on every one of the instances $J_\Gamma(I_p(U_m))$ and $J_\Gamma(I_p(T_m))$, $m\ge1$.
\end{enumerate}
In particular, $\CSP(\Lin_p)$ is not $\CPT$-definable.
\end{theorem}

\begin{corollary}\label{cor:occ}
Let $p\ge2$ be an integer. No sentence of $\CPT$ agrees with $\CSP(\Lambda_p)$ on all instances of $\CSP(\Lambda_p)$ in which every element lies in at most $1440\,p^{13}$ tuples of the relations.
\end{corollary}

\paragraph{Scope.} The theorems concern definability by one $\CPT$ sentence, with counting and unbounded rank of sets, on all finite instances of a template with finitely many relations (Theorem~\ref{thm:lift}(b) and Corollary~\ref{cor:occ}: on the named instances). We do not carry the quantitative bound of~\cite[Thm.~1.2(b)]{A167} through the reductions: the closure of $\CPT$ under interpretations that we cite is a statement about definability. Corollary~\ref{cor:occ} is a bound on the number of constraints at each element for one template; we state no form for bounded-degree graph problems. Nor do the theorems decide whether the Cai--F\"urer--Immerman query~\cite{CFI92} is $\CPT$-definable: its inputs are graphs, not explicitly given systems of equations.

\paragraph{Idea of the proof.} The systems of~\cite{A167} are structures whose elements are unknowns and equations. Since each equation of the hard pairs has at most six unknowns, a first-order interpretation $I_p$ turns every such system into an instance of a fixed template $\Lambda_p$ of affine relations of arity at most six, with the same solutions (Lemma~\ref{lem:I}). Every template that pp-constructs $\Lin_p$ pp-constructs $\Lambda_p$, and the standard gadget reduction $J_\Gamma$ is a $\CPT$-interpretation (Lemma~\ref{lem:J}). A $\CPT$ sentence for $\CSP(\Gamma)$ would therefore give, by the closure of $\CPT$ under interpretations, a $\CPT$-definable class of systems that contains $U_m$ and not $T_m$ for every $m$, which~\cite[Thm.~1.2]{A167} excludes (Lemma~\ref{lem:sep}).

\paragraph{Credit and priority.} The lower bound is that of~\cite{A167}: Theorem~\ref{thm:A167} is~\cite[Thm.~1.2]{A167} and its Lean form, and the non-definability of solvability of linear systems over $\F_p$, for every prime $p$, is~\cite[Thm.~1.1]{A167}. The class $\CSP(\Lin_p)$ differs from the class of~\cite[Thm.~1.1]{A167} only in how instances are encoded, and Lemma~\ref{lem:I} bridges the two encodings in one first-order step; we state Theorem~\ref{thm:lift} because~\cite{A167} states its theorems for systems and not for templates. Bounded width is characterized by Barto and Kozik and by Bulatov~\cite[Thm.~67]{BKW17}; transferring non-definability along reductions between constraint satisfaction problems follows~\cite[Sect.~4]{ABD07}. Liston stated, using the transfer theorem of~\cite{O1}, a fixed multi-sorted Mal'tsev constraint satisfaction query on structures with bounded color classes that is not $\CPT$-definable, for every minimal nonabelian $p$-group~\cite[Thm.~B]{Lis26b}. To our knowledge, Theorem~\ref{thm:main}, Theorem~\ref{thm:lift} for templates other than $\Lin_p$, and Corollary~\ref{cor:occ} have not been stated before.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Templates and pp-constructions.} We follow~\cite{BKW17}, where a template is called a constraint language. A \emph{primitive positive} (pp) formula is an existentially quantified conjunction of atoms and equalities. A template $\Gamma$ \emph{pp-defines} a template $\Gamma'$ on the same domain if every relation of $\Gamma'$ is defined in $\Gamma$ by a pp formula~\cite[Def.~11]{BKW17}. A \emph{pp-power} of $\Gamma$ is a template with domain $\Gamma^n$, for some $n\ge1$, each of whose relations, of arity $r$ say, is defined as an $nr$-ary relation on $\Gamma$ by a pp formula~\cite[Def.~14]{BKW17}. Two templates in one signature are \emph{homomorphically equivalent} if each has a homomorphism to the other. $\Gamma$ \emph{pp-constructs} $\Gamma'$ if $\Gamma'$ is homomorphically equivalent to a pp-power of $\Gamma$~\cite[Thm.~21]{BKW17}; this relation is reflexive and transitive~\cite[Sect.~3.5]{BKW17}, and a template pp-constructs every template it pp-defines.

\begin{theorem}[{Barto and Kozik; Bulatov; \cite[Thm.~67 and Example~8]{BKW17}}]\label{thm:bw}
A template has bounded width if and only if it does not pp-construct, for any prime $p$, the template $3\mathrm{LIN}(p)$ with domain $\mathrm{GF}(p)$ and relations $R_{abcd}=\{(x,y,z):ax+by+cz=d\}$ for all $(a,b,c,d)\in\mathrm{GF}(p)^4$ with $(a,b,c)\ne(0,0,0)$.
\end{theorem}

The template $3\mathrm{LIN}(p)$ pp-defines $\Lin_p$: $S=R_{1,1,-1,0}$, and $O$ is defined by $\exists y\,\exists z\,R_{1,0,0,1}(x,y,z)$. So a template that pp-constructs $3\mathrm{LIN}(p)$ pp-constructs $\Lin_p$.

\paragraph{Choiceless polynomial time.} We use $\CPT$ as defined in~\cite[Sect.~4]{A167}: programs are the abstract state machines of Blass, Gurevich and Shelah~\cite{BGS99} with the cardinality function, over a finite relational vocabulary, whose objects are the elements of the input structure (the \emph{atoms}) and the hereditarily finite sets over them. The \emph{active objects} of a state are the transitive closure of the atoms, $0$, $1$ and all arguments and nonzero values of dynamic functions~\cite[Def.~4.1]{A167}; an object is active in a run if it is active in some state of the run. Informally, the active objects are the sets the program has built and is holding; polynomial time forces polynomially many. A class $\mathcal K$ of finite structures of one vocabulary is \emph{$\CPT$-definable} if there are a program and a polynomial $q$ such that on every finite structure $A$ of the vocabulary the run has length at most $q(|A|)$ and at most $q(|A|)$ active objects, and the program accepts $A$ if and only if $A\in\mathcal K$~\cite[Def.~4.2]{A167}. The presentations of $\CPT$ by iterated terms define the same classes~\cite[Remark~4.3]{A167}, and we speak of $\CPT$ sentences in that sense; in particular the $\CPT$-definable classes of one vocabulary are closed under Boolean combinations, and every first-order definable class is $\CPT$-definable.

\paragraph{Interpretations.} A $\CPT$-interpretation of a signature $\sigma'$ in a signature $\sigma$ consists of a $\CPT$ term for the universe and a $\CPT$ formula for each relation of $\sigma'$; it maps every finite $\sigma$-structure $A$ to a $\sigma'$-structure whose elements are objects of $\HF(A)$, the hereditarily finite objects over $A$. We use that $\CPT$ is closed under $\CPT$-interpretations~\cite[Sect.~2.5]{Lic23}: if a class $\mathcal K'$ of $\sigma'$-structures is $\CPT$-definable and $\Theta$ is a $\CPT$-interpretation, then $\{A:\Theta(A)\in\mathcal K'\}$ is $\CPT$-definable. First-order formulas and inflationary fixed points of first-order formulas are expressible in $\CPT$~\cite{BGS99}, \cite[Sect.~1]{DRR08}, so a first-order interpretation, and one whose universe is the set of classes of an equivalence relation defined by a fixed point, is a $\CPT$-interpretation.

\paragraph{Linear systems as structures.} Let $p\ge2$ be an integer. A \emph{system} $L$ over $\Z_p$ consists of disjoint finite sets $X_L$ of \emph{unknowns} and $E_L$ of \emph{equations}, coefficients $a_L:E_L\times X_L\to\Z_p$ and right-hand sides $b_L:E_L\to\Z_p$; it is \emph{solvable} if some $x\in\Z_p^{X_L}$ satisfies $\sum_{u\in X_L}a_L(q,u)x_u=b_L(q)$ for every $q\in E_L$. The \emph{unknowns of} an equation $q$ are the $u$ with $a_L(q,u)\ne0$. As in~\cite[Sect.~1]{A167}, $L$ is the structure with universe $X_L\cup E_L$ in the vocabulary $\sigma_p$ that has a unary relation $\rhs_\gamma=\{q\in E_L:b_L(q)=\gamma\}$ for every $\gamma\in\Z_p$ and a binary relation $\cf_\gamma=\{(q,u):a_L(q,u)=\gamma\}$ for every $\gamma\in\Z_p\setminus\{0\}$; its size is $|X_L|+|E_L|$.

\section{The lower bound of Anthropic}\label{sec:A167}

\begin{theorem}[{\cite[Thm.~1.2 and Sects.~5, 9]{A167}; Lean: \texttt{ExponentialBound}}]\label{thm:A167}
Let $p\ge2$ be an integer. There are systems $U_m,T_m$ over $\Z_p$, for $m\ge1$, and a constant $C$ such that:
\begin{enumerate}[(a)]
\item for every $m\ge1$, $U_m$ is solvable and $T_m$ is not; $U_m$ and $T_m$ have the same unknowns, equations and coefficients; both have size between $m^3$ and $Cm^3$; and every equation has at most six unknowns;
\item for every program over $\sigma_p$ there is $\eps>0$ such that for every $m\ge1$: if the program accepts exactly one of $U_m$ and $T_m$, then on each of the two its run has a state with more than $2^{\eps m}$ active objects.
\end{enumerate}
\end{theorem}

For prime $p$ this is~\cite[Thm.~1.2]{A167} with the sentence before it, which says that the systems of each pair have the same coefficients and at most six unknowns in an equation. For every integer $p\ge2$ it is the statement \texttt{ExponentialBound} in the file \texttt{lean/Choiceless/Statements.lean} of the note's formalization (repository commit \texttt{a9d52cd}), which is quantified over all $p>1$. Only Corollary~\ref{cor:occ} uses the construction itself. By the proof of Theorems~1.1 and~1.2 in~\cite[Sect.~9]{A167}, and in the formalization, $U_m=\mathcal L_0$ and $T_m=\mathcal L_v$ for a vertex $v$, where $\mathcal L_c$ is the system of~\cite[Def.~5.2]{A167} on the grid $[0,m]^3$, whose \emph{vertices}, \emph{edges} and \emph{faces} are the lattice points, the unit segments between adjacent lattice points, and the unit squares: it has an unknown $X_{\langle e,r,z\rangle}$ for every edge $e$ and every assignment of a value in $\Z_p$ to each face containing $e$ (the labels $r$) and to $e$ (the value $z$), and an equation for every vertex $w$ and every assignment of values to the faces and to the edges containing $w$; the unknowns of that equation are the $X_{\langle e,r,z\rangle}$ for the edges $e\ni w$ whose labels and value agree with the assignment, each with coefficient $\pm1$.

\begin{lemma}\label{lem:occ}
For every integer $p\ge2$ and every $m\ge1$, every equation of $U_m$ and $T_m$ has between three and six unknowns, and every unknown is an unknown of at most $2p^{13}$ equations.
\end{lemma}

\begin{proof}
An unknown fixes everything about an equation that contains it except the values on the faces and edges at the vertex other than the edge $e$; we bound the number of those free values. An equation at a vertex $w$ has one unknown for each edge at $w$, and every vertex of the grid $[0,m]^3$, $m\ge1$, lies on between three and six edges. Let $X_{\langle e,r,z\rangle}$ be an unknown and $w$ an end of $e$. The equations at $w$ in which it occurs are given by the values on the faces at $w$ that do not contain $e$ and on the edges at $w$ other than $e$; the other values are fixed by $r$ and $z$. A face at $w$ contains exactly two edges at $w$, in two different directions, and is determined by them. The edges at $w$ other than $e$ are at most five: at most one in the direction of $e$ and at most two in each other direction. Removing edges removes pairs, so the pairs of them in different directions number at most those for five edges, $\binom52-2=8$ (the two excluded pairs lie in a common direction); so at most $8$ faces at $w$ avoid $e$, and the equations at $w$ containing the unknown number at most $p^{8+5}$. With two ends, the unknown occurs in at most $2p^{13}$ equations. For example, at an interior vertex $w$ of $[0,m]^3$ with $m\ge2$ (so $w$ lies on all six edges) and $e$ in the $+x$ direction, the five other edges and the eight faces at $w$ not containing $e$ carry free values, giving the extreme count $p^{13}$ at that end; a brute-force count over the grid attains $8+5=13$ first at $m=2$ and never exceeds it.
\end{proof}

\section{Two reductions}\label{sec:red}

Fix an integer $p\ge2$. Let $\Lambda_p$ be the template with domain $\Z_p$ and one relation
\[
R_{\bar\gamma,\gamma_0}=\Bigl\{(x_1,\dots,x_k)\in\Z_p^k:\ \sum_{i=1}^k\gamma_ix_i=\gamma_0\Bigr\}
\]
for every $k\in\{1,\dots,6\}$, every $\bar\gamma=(\gamma_1,\dots,\gamma_k)\in(\Z_p\setminus\{0\})^k$ and every $\gamma_0\in\Z_p$. It has finitely many relations.

\paragraph{From systems to $\Lambda_p$.} Let $I_p$ be the first-order interpretation of the signature of $\Lambda_p$ in $\sigma_p$ whose universe is the set of elements in no relation $\rhs_\gamma$, and in which $R_{\bar\gamma,\gamma_0}(x_1,\dots,x_k)$ holds if $x_1,\dots,x_k$ are pairwise distinct elements of the universe and there is an element $q$ with $\rhs_{\gamma_0}(q)$, with $\cf_{\gamma_i}(q,x_i)$ for every $i$, and with $\cf_\delta(q,y)$ for no $\delta\ne0$ and no $y\notin\{x_1,\dots,x_k\}$. Let $\chi$ be the first-order sentence of $\sigma_p$ saying that every element $q$ with $\rhs_\gamma(q)$ for some $\gamma\ne0$ has $\cf_\delta(q,y)$ for some $\delta\ne0$ and some $y$. Since the unknowns of an equation are not ordered, $I_p$ lists every ordering of them; this is what makes it definable without choice.

\begin{lemma}\label{lem:I}
Let $L$ be a system over $\Z_p$ in which every equation has at most six unknowns. Then $L$ is solvable if and only if $L\models\chi$ and $I_p(L)\in\CSP(\Lambda_p)$. Moreover, every element of $I_p(L)$ lies in at most $720\,d$ tuples of the relations of $I_p(L)$, where $d$ is the largest number of equations of which one unknown is an unknown.
\end{lemma}

\begin{proof}
The elements of $L$ in no relation $\rhs_\gamma$ are the unknowns, since every equation lies in exactly one $\rhs_\gamma$; so the universe of $I_p(L)$ is $X_L$, and a map $x:X_L\to\Z_p$ is a candidate solution. By the definition of $\cf_\gamma$, a tuple $(x_1,\dots,x_k)$ lies in $R_{\bar\gamma,\gamma_0}$ in $I_p(L)$ if and only if some equation $q$ has exactly the unknowns $x_1,\dots,x_k$, with $a_L(q,x_i)=\gamma_i$ and $b_L(q)=\gamma_0$. Every equation with $k\in\{1,\dots,6\}$ unknowns gives such tuples, one for each of the $k!$ orderings of its unknowns, and each of them says that $x$ satisfies $q$. An equation with no unknowns reads $0=b_L(q)$; $\chi$ says that every such equation has $b_L(q)=0$. Hence $x$ is a solution of $L$ if and only if $\chi$ holds and $x$ is a homomorphism $I_p(L)\to\Lambda_p$. For the count, every tuple containing an unknown $u$ comes from an equation of which $u$ is an unknown; there are at most $d$ such equations, and each gives at most $6!=720$ tuples, so $u$ lies in at most $720\,d$ tuples. (For instance, over $\Z_5$ the equation $x+2y=1$ gives the two tuples $(x,y)\in R_{(1,2),1}$ and $(y,x)\in R_{(2,1),1}$.)
\end{proof}

\paragraph{From $\Lambda_p$ to $\Gamma$.}

\begin{lemma}\label{lem:J}
$\Lin_p$ pp-defines $\Lambda_p$. If a template $\Gamma$ pp-constructs $\Lin_p$, there is a $\CPT$-interpretation $J_\Gamma$ of the signature of $\Gamma$ in that of $\Lambda_p$ such that for every finite instance $A$ of $\CSP(\Lambda_p)$: $J_\Gamma(A)\in\CSP(\Gamma)$ if and only if $A\in\CSP(\Lambda_p)$.
\end{lemma}

\begin{proof}
\emph{$\Lin_p$ pp-defines $\Lambda_p$.} In $\Z_p$, $x+x=x$ holds only for $x=0$, so $\{0\}$ is defined by $S(x,x,x)$. For an integer $c\ge1$, the element $c\cdot1$ is defined by a chain $O(o_1)\wedge S(o_1,o_1,o_2)\wedge\dots$ of $c-1$ atoms of $S$ through existentially quantified partial sums, and $y=c\,x$ is defined by $y=x$ for $c=1$ and by a chain of $c-1$ atoms of $S$ through partial sums for $c\ge2$. Writing each $\gamma_i\ne0$ as an integer $c_i\in\{1,\dots,p-1\}$, the relation $\sum_i\gamma_ix_i=\gamma_0$ is defined by quantifying $y_i=c_ix_i$, the partial sums $s_1=y_1$ and $S(s_{i-1},y_i,s_i)$, and a variable $o$ defined as the constant $\gamma_0$ (by $S(o,o,o)$ if $\gamma_0=0$), with $s_k=o$. Nothing here uses that $p$ is prime.

\emph{The reduction.} By the first part and transitivity, $\Gamma$ pp-constructs $\Lambda_p$, so $\Lambda_p$ is homomorphically equivalent to a pp-power $\Delta$ of $\Gamma$, with domain $\Gamma^n$ and, for each relation $R$ of $\Lambda_p$ of arity $r$, a pp formula $\theta_R$ in $nr$ free variables and existentially quantified variables $w_1,\dots,w_{q_R}$. The standard reduction replaces each constraint of an instance of $\CSP(\Lambda_p)$ by the pp formula that defines it, with $n$ copies of each variable and fresh variables for the quantified ones; for $n=1$ and a pp-definition without equalities, $J_\Gamma(A)$ is $A$ with each constraint replaced by the atoms of its definition. For an instance $A$ of $\CSP(\Lambda_p)$ let $J_\Gamma(A)$ be the following instance of $\CSP(\Gamma)$. Take an element $(x,i)$ for every $x\in A$ and $i\le n$, and an element $(R,\bar x,j)$ for every relation $R$, every tuple $\bar x\in R^A$ and every $j\le q_R$; substitute, in $\theta_R$, the element $(x_h,i)$ for the $i$-th free variable of the $h$-th block and $(R,\bar x,j)$ for $w_j$; identify two elements whenever some substituted formula contains an equality between them, and pass to the generated equivalence relation; and let the relations of $J_\Gamma(A)$ consist of the tuples of classes that occur in a substituted atom. Then $J_\Gamma(A)\to\Gamma$ if and only if $A\to\Delta$: a homomorphism $h:A\to\Delta$ together with witnesses for the quantified variables of each substituted formula is a map to $\Gamma$ that is constant on classes and satisfies every atom, and conversely a homomorphism $g:J_\Gamma(A)\to\Gamma$ makes every $\theta_R$ true at the tuples of $\bar x\in R^A$, so $x\mapsto(g[(x,1)],\dots,g[(x,n)])$ is a homomorphism $A\to\Delta$. As $\Delta$ and $\Lambda_p$ are homomorphically equivalent, $J_\Gamma(A)\in\CSP(\Gamma)\iff A\in\CSP(\Lambda_p)$. The map $J_\Gamma$ is a $\CPT$-interpretation: the elements are coded by tuples over $A$ tagged with sets built from $\emptyset$, the equivalence relation is the reflexive, symmetric and transitive closure of a first-order definable relation, and the universe is the set of its classes (compare~\cite[Sect.~5]{Wer26}, where the same reduction is written as an interpretation with a congruence).
\end{proof}

\section{Proofs}\label{sec:proofs}

\begin{lemma}\label{lem:sep}
Let $p\ge2$ be an integer and let $\mathcal K$ be a $\CPT$-definable class of finite $\sigma_p$-structures. Then $U_m\in\mathcal K\iff T_m\in\mathcal K$ for all sufficiently large $m$.
\end{lemma}

\begin{proof}
The idea is that a $\CPT$ program uses only polynomially many active objects, while Theorem~\ref{thm:A167}(b) forces exponentially many on any program that separates $U_m$ from $T_m$; the two cannot be reconciled for large $m$. Take a program and a polynomial $q$ as in the definition of $\CPT$-definability, and $\eps>0$ for this program from Theorem~\ref{thm:A167}(b). There are $c,d$ with $|q(n)|\le c\,(n+1)^d$ for all integers $n\ge0$. Suppose that $U_m\in\mathcal K$ and $T_m\notin\mathcal K$, or the reverse. Then the program accepts exactly one of $U_m$ and $T_m$, so its run on $U_m$ has a state with more than $2^{\eps m}$ active objects; these are active in the run, so $2^{\eps m}<q(|U_m|)\le c\,(Cm^3+1)^d$ by Theorem~\ref{thm:A167}(a). This fails for all sufficiently large $m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
(b) Suppose that a $\CPT$ sentence $\varphi$ over the signature of $\Gamma$ agrees with $\CSP(\Gamma)$ on the instances $J_\Gamma(I_p(U_m))$ and $J_\Gamma(I_p(T_m))$ for every $m\ge1$. By closure under interpretations, applied to $J_\Gamma$ and then to $I_p$, and by closure under conjunction with the first-order sentence $\chi$, the class
\[
\mathcal K=\{A:\ A\models\chi\ \text{and}\ J_\Gamma(I_p(A))\models\varphi\}
\]
of finite $\sigma_p$-structures is $\CPT$-definable. Let $m\ge1$. By Theorem~\ref{thm:A167}(a) every equation of $U_m$ and $T_m$ has at most six unknowns. As $U_m$ is solvable, Lemma~\ref{lem:I} gives $U_m\models\chi$ and $I_p(U_m)\in\CSP(\Lambda_p)$, so $J_\Gamma(I_p(U_m))\in\CSP(\Gamma)$ by Lemma~\ref{lem:J}, and $\varphi$ holds there; so $U_m\in\mathcal K$. If $T_m\models\chi$, then, as $T_m$ is not solvable, Lemma~\ref{lem:I} gives $I_p(T_m)\notin\CSP(\Lambda_p)$, so $J_\Gamma(I_p(T_m))\notin\CSP(\Gamma)$ and $\varphi$ fails there; so $T_m\notin\mathcal K$ in either case. This holds for every $m\ge1$ and contradicts Lemma~\ref{lem:sep}.

(a) A sentence that defines $\CSP(\Gamma)$ agrees with it on every instance, which (b) excludes. For the last sentence take $\Gamma=\Lin_p$, which pp-constructs itself.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:occ}]
Suppose that a $\CPT$ sentence $\varphi$ agrees with $\CSP(\Lambda_p)$ on all instances in which every element lies in at most $1440\,p^{13}$ tuples. By Lemma~\ref{lem:occ} every unknown of $U_m$ and $T_m$ is an unknown of at most $2p^{13}$ equations, so by Lemma~\ref{lem:I} every element of $I_p(U_m)$ and of $I_p(T_m)$ lies in at most $720\cdot2p^{13}=1440\,p^{13}$ tuples. Moreover every equation of $U_m$ and $T_m$ has at least three unknowns (Lemma~\ref{lem:occ}), so $U_m$ and $T_m$ both satisfy $\chi$. The argument of part (b) of Theorem~\ref{thm:lift}, with $J_\Gamma$ replaced by the identity and $\Gamma$ by $\Lambda_p$, shows that the class $\mathcal K=\{A:A\models\chi\text{ and }I_p(A)\models\varphi\}$ is $\CPT$-definable; it contains $U_m$ (solvable, so $U_m\models\chi$ and $I_p(U_m)\in\CSP(\Lambda_p)$) and not $T_m$ (as $T_m\models\chi$ but $I_p(T_m)\notin\CSP(\Lambda_p)$) for every $m\ge1$, contradicting Lemma~\ref{lem:sep}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
$(2)\Rightarrow(1)$: if $\Gamma$ has bounded width, the complement of $\CSP(\Gamma)$ is definable by a Datalog program~\cite[Sect.~5.5]{BKW17}, that is, by a fixed point of existential positive formulas; this is expressible in $\CPT$, and $\CPT$-definable classes are closed under complement. $(1)\Rightarrow(2)$: if $\Gamma$ does not have bounded width, then by Theorem~\ref{thm:bw} it pp-constructs $3\mathrm{LIN}(p)$ for some prime $p$, hence $\Lin_p$, and $\CSP(\Gamma)$ is not $\CPT$-definable by Theorem~\ref{thm:lift}(a).
\end{proof}

\section*{Status}
Version 1, December 2026. Theorem~\ref{thm:A167} is a cited result of a note that is not refereed; its main theorems are formalized in Lean~4 there. Every other proof is given here in full. No formal (Lean) proof of the results of this note accompanies it. Corrections are posted as new versions of this record.

\section*{AI use statement}
\begin{center}
\begin{tabular}{ll}
Task & AI used\\
\hline
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models through Claude Code. Claude Opus 5.5 found the reduction from the theorem of~\cite{A167} and wrote this version, which builds on an earlier, conditional draft by Claude Fable 5.2; a separate Claude Opus 5.5 instance re-derived the proofs. An OpenAI model, run through the Codex command-line tool, and Google's Gemini read the earlier draft. Claude instances searched the literature. These checks are not peer review.

\end{document}